\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,left=37mm,right=37mm,top=34mm,bottom=34mm,headheight=16pt]{geometry}
\usepackage{microtype,xcolor,fancyhdr}
\definecolor{ink}{RGB}{20,58,83}
\definecolor{link}{RGB}{0,91,105}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A regular cubic boundary and a counterexample to integral Chabauty--Kim equality},pdfauthor={},pdfsubject={Integral points, unipotent Kummer maps and finite descent}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\OO}{\mathcal O}
\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\eps}{\varepsilon}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\loc}{\operatorname{loc}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Cl}{\operatorname{Cl}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}A regular cubic boundary and a\\[4pt]
counterexample to integral\\[4pt]Chabauty--Kim equality\par}
\end{center}
\begin{abstract}
Let $\X$ be the complement in $\PP^1_{\Z}$ of the zeros of
$T^3-5TZ^2-5Z^3$, based at infinity. Its integral points are
$\infty$ and $-1$. At $p=3$ the Chabauty--Kim locus is exactly
$\{\infty,-1,0\}$ at every positive depth. The rational point $0$
survives for every odd good prime. At $5$ all three distances to the
punctures have valuation $1/3$, so their ratios have trivial unipotent
Kummer classes. The boundary is regular and irreducible, and its primitive
binary discriminant is uniquely minimal up to integral projective change.
No rational coordinate makes both $0$ and $\infty$ integral.
We extend the example to a positive-density set of cubic parameters,
give a criterion for rational path classes on punctured lines, and
construct models with arbitrarily many extra classes. For the cubics,
finite abelian descent projects at $3$ to precisely the integral points.
These examples disprove eventual equality for the formulation
allowing reduced horizontal boundaries with nonreduced special fibres.
\end{abstract}

\begingroup\small\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*\l@section[2]{\vskip 1.6pt\@dottedtocline{1}{0pt}{2.1em}{#1}{#2}}
\makeatother
\tableofcontents
\endgroup
\clearpage
\section{The counterexample}\label{sec:intro}

Let $t=T/Z$ on the projective line and put
\[
 F(T,Z)=T^3-5TZ^2-5Z^3,\qquad D=V(F),\qquad
 \X=\PP^1_{\Z}\setminus D.
\]
Consider the section $t=0$. Substitution gives $F(0,1)=-5$, so this section meets
$D$ at $5$. Over a splitting field write
$F(T,Z)=\prod_{i=1}^3(T-\alpha_i Z)$. Evaluation at the same point gives
\[
 v_5(-\alpha_1)=v_5(-\alpha_2)=v_5(-\alpha_3)=\tfrac13,
 \qquad v_5(5)=1.
\]
An integral section disjoint from $D$ would give three zero valuations
in primitive coordinates. The geometric abelianization of the punctured
line measures their differences. All the differences vanish. We will
see why, away from the coefficient prime, passing to higher unipotent
quotients cannot recover the common value.

We use the loci of Balakrishnan, Dan-Cohen, Kim and Wewers
\cite[\S\S2--3]{BDCKW}. Thus $L_n(\X,b,p)$ uses the descending central
series, the crystalline condition at the odd good prime $p$, and actual
integral local Kummer images away from $p$. The definitions are given
in Section~\ref{sec:setting}.

\begin{thm}\label{thm:main}
Take $b=\infty$. The horizontal divisor $D$ is irreducible and regular.
The bad primes of the pointed pair are $5$ and $7$. For every $n\geq1$,
\[
 \X(\Z)=\{\infty,-1\},\qquad
 L_n(\X,\infty,3)=\{\infty,-1,0\}.
\]
For every odd $p\ne5,7$ the same three points belong to every
$L_n(\X,\infty,p)$. Their local classes at $p$ are pairwise different
already at depth one. The witnesses are the compatible global path
torsors of the three rational points.
\end{thm}

\begin{thm}\label{thm:min}
Among primitive integral forms obtained from $F$ by rational projective
substitution and rescaling, the minimum of the absolute discriminant
is $175$. The minimizing substitutions are precisely the integral
projective changes. No rational projective substitution makes both
$\infty$ and $0$ integral on the complement of the transformed horizontal
boundary, even locally at $5$.
\end{thm}

Theorem~\ref{thm:main} answers the universal question in entry 187 of
the December 23 version of ProofAtlas \cite{Atlas} in the negative.
It contradicts Conjecture 3.1 of \cite{BDCKW} in the first case of its
model definition. The distinction between a regular divisor and a
divisor smooth over the base is essential. For instance the fibre of
our divisor at $5$ has ring $\F_5[t]/(t^3)$. The total divisor is the
spectrum of the integers of a cubic field. The open model itself is
smooth over $\Z$.

The failure is also visible globally. In the terminology of
\cite[\S3.3]{BDCKW}, the global Kummer map fails at every depth to
surject onto the Selmer classes whose localization at $p$ also comes
from a local integral point (SGK). In this example there is no
coincidence at $p$ of the extra point with an integral point. Indeed at
$3$, if a local point has the Kummer class of an integral point, the
depth-one computation and separation force equality with that point.
This is the injectivity assertion relative to integral points (ILK).

\subsection{Further results}

Several features of the example can be varied independently.
We state three consequences here to clarify the different roles of
the geometry, the global unit group and the choice of coefficients.

\begin{itemize}
\item For a regular boundary of degree $r$ avoiding $\infty$, we
characterize the rational points whose own path torsors pass all the
tests. For a primitive pair $[A:B]$, each prime dividing
the boundary value must occur to exponent one and the entire geometric
boundary must reduce to the point $[A:B]$ there. Section~\ref{sec:regular}
proves a necessary and sufficient criterion.
\item Infinitely many pairwise nonisomorphic cubic opens have the same
exact answer at $3$. In Section~\ref{sec:family} we replace $5$ by $-m$
for a positive-density set of $m$. The number of primes at which the
extra point fails integrality can be arbitrarily large.
\item For all these cubics a degree-three cover removes
$0$ from the projection to $3$ of the integral adelic set surviving
finite abelian descent. Section~\ref{sec:finite} computes this projection
exactly. The cover retains information about divisibility by $3$ lost
upon passage to a $\Q_3$-vector space.
\end{itemize}

For comparison, Sections~\ref{sec:units}--\ref{sec:many} give
examples with rational units. One can prescribe independently which of
arbitrarily many rational points cease to be integral while keeping all
loci fixed in a common coordinate. The cubic has no nonconstant rational
units, so its upper bound calls for descent of units from a splitting
field. Section~\ref{sec:refined} treats the full refined locus and the
scope of the examples.

\subsection{Relation to the literature}

Kim's work on Siegel's theorem \cite{KimSiegel} and the unipotent
Albanese map \cite{KimAlb} supplies the framework in which local points
are compared with global torsors. The use of puncture coordinates is
classical in the study of fundamental groups of open curves
\cite{Deligne,DG}. For the thrice-punctured line, explicit computations
have developed through depth-two equations \cite{DCW,DCW2},
polylogarithmic methods \cite{CDC1,CDC2}, and refined local conditions
\cite{Best,BKL}. These results are sensitive to the field of definition
of the punctures and to the primes that are inverted. Our cubic is a
form of the thrice-punctured line with a transitive Galois action on its
three punctures.

Kim and Tamagawa \cite{KT} relate local paths away from $p$ to
reduction. Betts and Dogra \cite{BD} describe a much broader local
theory by means of reduction graphs. Local constancy for general
pro-unipotent Kummer maps is treated in \cite{BettsLocal}. Here the
mixed Tate structure after a finite splitting extension permits a
direct calculation on the whole local cohomology set.

Extra points at small depth and finiteness of loci are separate
questions from eventual equality. See Bianchi \cite{Bianchi}
for explicit depth-two phenomena and Betts \cite{BettsWeights} for
effective bounds using filtrations. In our cubic case, depth-one
finiteness already follows from Leonhardt, L\"udtke and M\"uller
\cite[Theorem A and \S4]{LLM}. The calculations below determine
the individual points and exhibit the global paths that persist.
Work on dimension inequalities and finiteness \cite{Zehavi,Goel}
concerns questions that allow a finite exceptional set. A further
distinction concerns passage to a chosen quotient, for which see
\cite{Li,CDL}. Here the survival assertion is for every full
descending central quotient.

\section{Models, paths and local conditions}\label{sec:setting}

\subsection{The quantifiers}

We fix the conventions in \cite[\S\S2.1--2.9]{BDCKW} and
\cite{Atlas}. In genus zero an allowed model is
$\PP^1_{\Z}\setminus D$ for a reduced horizontal divisor having at
least three geometric points in characteristic zero. The other cases
involve a regular minimal model of a proper curve of genus at least
two, or a regular minimal compactification of positive genus with a
nonempty reduced horizontal divisor removed. A single instance in the
first case suffices. We always choose an integral base section and have
no need of the alternative involving an integral tangent vector.
For tangential localization see \cite{KimTan}.

Write $X=\X_{\Q}$ and $G_K=\Gal(\overline K/K)$ for a field $K$ of
characteristic zero with a chosen algebraic closure. Set
\[
 U=\pi_1^{\mathrm{un},\mathrm{\acute et}}(X_{\overline\Q},b)_{\Q_p},
 \qquad U^1=U,\qquad U^{j+1}=[U,U^j],\qquad U_n=U/U^{n+1},
\]
with closed subgroups understood. Thus $U_1$ is a vector group.
We use the Galois action defined by the rational base point. Write
$P_n(b,x)$ for the right torsor of paths from $b$ to $x$ at level $n$.
A geometric path $u$ yields a cocycle $a_\sigma=u^{-1}\sigma(u)$ after
passage to the unipotent quotient. A change by $h$ gives
\[
 a_\sigma\longmapsto h^{-1}a_\sigma\sigma(h).
\]
All nonabelian cohomology below uses continuous cocycles with values
in the groups of $\Q_p$-points. The neutral class means that a fixed
path exists in this quotient. Geometric paths, base change and the
action of maps on path torsors can be constructed with fibre functors
as in \cite{SGA,KimAlb}. A fixed path after unipotent completion
need not come from a fixed path in the full profinite set.

Choose a finite set $T$ of finite primes containing $p$ and all the bad
primes of the pointed pair, and let $G_{\Q,T}$ denote the Galois group
unramified outside $T$ and the infinite place. Let $j_{\ell,n}$ be the
local Kummer map on $X(\Q_\ell)$, with its restriction to integral points
understood where indicated. The global Selmer set consists of classes
$c\in H^1(G_{\Q,T},U_n)$ such that
\begin{align*}
 \loc_p c&\in H^1_f(G_{\Q_p},U_n),\\
 \loc_\ell c&\in j_{\ell,n}(\X(\Z_\ell))\qquad(\ell\ne p).
\end{align*}
Here $H^1_f$ is the crystalline condition, expressed by triviality
after extension to the crystalline period ring. We write
\[
 L_n=\{z\in\X(\Z_p): j_{p,n}(z)=\loc_p c
                \text{ for some }c\in\Sel^n(\X)\}.
\]
We use actual classes in this definition. The distinction from a
scheme-theoretic image will be considered separately.

Two inputs from the construction of these maps
\cite[\S\S2.2--2.7]{BDCKW} are that good reduction away from $p$
gives an unramified action on $U_n$ and that paths of integral local
points at good $p$ are crystalline. In particular there are inclusions
\begin{equation}\label{eq:nested}
 \X(\Z)\subseteq L_{n+1}\subseteq L_n\subseteq\X(\Z_p).
\end{equation}
The middle inclusion follows by projecting the same cocycle. The
question asks for a depth, allowed to depend on all the fixed data,
at which $L_n=\X(\Z)$ and hence equality holds at all greater depths.

\subsection{Integral coordinates}

A section of $\PP^1_{\Z}$ is a primitive pair $[A:B]$ of integers
up to simultaneous sign. This follows by trivializing its invertible
quotient of $\Z^2$. A unimodular transformation sends any such base
section to $\infty=[1:0]$. If the section avoids the horizontal divisor,
the primitive homogeneous equation of that divisor then has leading
coefficient $\pm1$. Normalize the sign and write
\[
 F(T,Z)=\prod_{i=1}^r(T-\alpha_i Z),\qquad
 f(t)=F(t,1)\in\Z[t].
\]
We allow general $F$ in the lemmas below. The $\alpha_i$ are distinct
algebraic integers. Conversely a monic separable polynomial yields a
finite flat divisor disjoint from infinity. The map
$\Z[t]/(f)\to\Q[t]/(f)$ is injective by freeness, so this divisor is
reduced. Fibrewise reducedness would require additional conditions on
the discriminant.

With primitive coordinates over $\Z_\ell$, the section avoids the
divisor if and only if $F(A,B)$ is a unit. Hence
\begin{equation}\label{eq:integral}
 [A:B]\in\X(\Z)\quad\Longleftrightarrow\quad F(A,B)=\pm1
 \qquad(\gcd(A,B)=1).
\end{equation}
We take the good primes here to be the primes where the
compactification and the marked boundary have good reduction. The
smoothness of the open subscheme alone holds even at the collision
primes.

\subsection{Two kinds of witness}

For rational $x\in X(\Q)\cap\X(\Z_p)$ we distinguish two
assertions. The path class of $x$ can itself satisfy the Selmer
conditions. Alternatively, the localization of some Selmer class
can agree with $j_{p,n}(x)$. The second assertion defines membership
in $L_n$. The first implies it and is especially useful for proving
lower bounds. Our valuation criteria concern the first assertion.
The upper bound in the cubic will be proved for an arbitrary witnessing
global class, even when the local point is not known to be rational.

\section{Local cohomology away from \texorpdfstring{$p$}{p}}\label{sec:local}

Throughout this section $K$ is a finite extension of $\Q_\ell$ with
$\ell\ne p$. Let $X/K$ be a projective line with a Galois-stable
set of $r\ge3$ geometric points removed and with base point $\infty$.
The finite punctures are denoted by $\alpha_i$. At this stage we do
not require them to be integral. For $i\ne j$ put
\[
 g_{ij}([A:B])=\frac{A-\alpha_i B}{A-\alpha_j B}.
\]
These are units over a finite Galois splitting field $K'$ and take
the value $1$ at $\infty$. Extend $v_\ell$ to $K'$ with
$v_\ell(\ell)=1$.

\begin{prop}\label{prop:local}
The projection
\[
 H^1(G_K,U_n)\longrightarrow H^1(G_K,U_1)
\]
is injective for every $n$. For $x,y\in X(K)$ the following are
equivalent.
\begin{enumerate}
\item The local path classes of $x,y$ agree at some positive depth.
\item They agree at every positive depth.
\item $v_\ell(g_{ij}(x))=v_\ell(g_{ij}(y))$ for every $i,j$ with $i\ne j$.
\end{enumerate}
\end{prop}

\subsection{Abelian coordinates}

Fix $j=r$. The geometric units modulo constants identify under the
divisor map with the degree-zero lattice on the punctures. Every
degree-zero divisor on the geometric line is principal. The divisors
$[\alpha_i]-[\alpha_r]$ form a basis of this lattice. Consequently
the maps $g_{ir}$ induce an isomorphism
\begin{equation}\label{eq:split}
 U_1|_{G_{K'}}\simeq \Q_p(1)^{r-1}.
\end{equation}
One way to check the integral calculation underlying this assertion is
to use the geometric Kummer sequence. The geometric open curve has
trivial Picard group, since deleting one point already kills the
generator of the Picard group of the projective line. Units modulo
$p^a$-th powers therefore give its entire first cohomology with
$\mu_{p^a}$ coefficients. Dualizing the description in terms of the
abelianized geometric fundamental group, then taking limits and
tensoring with $\Q_p$, gives \eqref{eq:split}. This also makes the
Galois permutation of the coordinates $g_{ij}$ explicit.

In the tower of covers $w^{p^a}=g_{ir}$ a path carries the compatible
roots $1$ at the base point to roots $w_a$ at the endpoint. The action
on the path gives the cocycle $\sigma(w_a)/w_a$. Thus the $i$-th
coordinate of the path class is precisely the ordinary multiplicative
Kummer class. This description applies equally at the coefficient
prime and over number fields.

By Hilbert's Theorem 90 and the Kummer sequence the local cohomology
$H^1(G_{K'},\Q_p(1))$ is the rationalized pro-$p$ completion of
$K'^\times$. Its unit contribution vanishes, since principal units
are pro-$\ell$ and the residue unit group is finite. Its remaining
coordinate is valuation, up to a nonzero scalar depending on
normalization \cite{SerreLocal,NSW}. Restriction to $G_{K'}$ is
injective in vector-space cohomology in degree one. Indeed
corestriction after restriction multiplies by $[K':K]$, invertible
in $\Q_p$ even if $p$ divides the degree. This proves the valuation
test at depth one.

\subsection{Central layers}

Write $W_j=U^j/U^{j+1}$ for $j\ge2$. The associated graded Lie algebra
is generated in degree one. More explicitly, modulo commutators of
length $j+1$, the length-$j$ commutator depends multilinearly on its
inputs modulo $U^2$, and the resulting iterated brackets span $W_j$.
Thus $W_j$ is a quotient of $U_1^{\otimes j}$. Over $K'$ the action
on this tensor power is scalar by the $j$-th cyclotomic twist. Every
quotient is a sum of copies of $\Q_p(j)$.

\begin{lem}\label{lem:vanish}
For $j\ge2$ one has $H^1(G_K,W_j)=0$. Also $H^0(G_K,W_j)=0$, with
the latter vanishing valid for $W_1=U_1$ as well.
\end{lem}
\begin{proof}
It suffices to work over $K'$ by restriction and corestriction. Write
$q$ for its residue field cardinality and $\phi$ for an arithmetic
Frobenius. The twist $\Q_p(j)$ is unramified, and $\phi$ acts by
$q^j$. This gives the assertion on invariants.

A cocycle on $G_{K'}$ restricts to a continuous homomorphism on inertia.
Its image is compact in an additive $p$-adic group and it kills wild
inertia. On tame inertia, conjugation by $\phi$ raises an element to
the $q$-th power. This follows from the action on compatible roots of
a uniformizer of orders prime to $\ell$ \cite{SerreLocal}. The cocycle
identity for $\phi\tau\phi^{-1}$ now gives
\[
 q\,c(\tau)=q^j c(\tau).
\]
Thus the homomorphism vanishes for $j\ge2$. The remaining unramified
cocycle is a coboundary since $q^j-1$ is invertible in $\Q_p$.
Indeed subtract the coboundary of $c(\phi)/(q^j-1)$ and use density
of powers of Frobenius in the unramified quotient.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:local}]
Suppose two cocycles have equivalent projections to $U_{j-1}$. Lift
the conjugating element to $U_j(\Q_p)$, which is possible using
exponential coordinates for unipotent groups in characteristic zero.
After changing one representative their projections agree identically.
Their pointwise quotient takes values in $W_j$. Since $W_j$ is
central, the cocycle identities give the ordinary additive cocycle
identity for this quotient with the original Galois action. By
Lemma~\ref{lem:vanish} it is a coboundary. A final change by an element
of $W_j$ identifies the two cocycles. Induction gives the injection.
The equivalences follow from the abelian calculation and the
projections to level one.
\end{proof}

In this proof centrality is essential. A general nonabelian fibre
calculation can involve twisting the action on the kernel
\cite{SerreGal}. Here the conjugation action on each successive kernel
is trivial. No surjectivity statement for the projection in the
proposition is required.

\subsection{Application to integral images}

\begin{cor}\label{cor:neutral}
For a model as in Section~\ref{sec:setting} with $b=\infty$, the
image $j_{\ell,n}(\X(\Z_\ell))$ is the singleton neutral class for
every $\ell\ne p$. A point $[A:B]$ of $X(\Q_\ell)$ belongs to the
inverse image of this class if and only if
\begin{equation}\label{eq:common}
 v_\ell(A-B\alpha_i)=h_\ell\quad\text{for every }i
\end{equation}
for a common value $h_\ell$. One may use any nonzero representative
of the projective coordinates.
\end{cor}
\begin{proof}
For primitive integral coordinates each factor is integral and their
product is a unit on the open model. Each factor must be a unit.
Apply Proposition~\ref{prop:local} with $y=\infty$. Rescaling the pair
adds the same constant to all the valuations. The section $\infty$
attains the neutral class.
\end{proof}

There is a compatible path statement as well. The fixed subgroup
$U_n(\Q_p)^{G_K}$ is trivial by induction through the central series,
using the invariant calculation in Lemma~\ref{lem:vanish}. If a path
torsor has a fixed point at each level, this point is unique there.
Its projections must then agree with the unique fixed points at all
lower levels. This observation permits passage to the full inverse
limit without any interchange of an inverse limit with a set of
cohomology classes.

\begin{cor}\label{cor:comparison}
Suppose two pointed models in the genus-zero case have integral base
sections, isomorphic pointed generic fibres over $\Q$, and the given
isomorphism extends to an isomorphism over $\Z_p$ at a common good
prime. Then their Selmer sets and their loci agree at every depth
under these identifications.
\end{cor}
\begin{proof}
Choose $T$ containing the bad primes for both models and $p$. The
global groups, localization maps and crystalline condition identify
under the pointed generic isomorphism. All the other local images are
neutral by Corollary~\ref{cor:neutral}, applied after separate integral
coordinate changes. At $p$ the assumed integral isomorphism identifies
both domains and the Kummer maps. Independence of auxiliary primes
in $T$ is also clear here. A class locally neutral at an additional
good prime away from $p$ restricts to the identity on inertia because
inertia acts trivially on $U_n$.
\end{proof}

\section{Regular boundaries and rational path classes}\label{sec:regular}

For a monic boundary as above, let $C(F)$ be the set of primes $\ell$
such that $\overline f(t)=(t-c)^r$ for some $c\in\F_\ell$. Equivalently
the geometric special fibre has a single point of support. Indeed
a unique geometric point is Frobenius fixed. This is a finite set
contained in the prime support of $\disc F$. We take the discriminant
of a monic binary form to be that of its dehomogenization.

\begin{thm}\label{thm:own}
Let $x=[A:B]\in X(\Q)$ be primitive and integral at a good odd $p$.
The following conditions are equivalent.
\begin{enumerate}
\item The global rational path class of $x$ belongs to $\Sel^1(\X)$.
\item Its path classes belong to $\Sel^n(\X)$ for every $n\ge1$.
\item Equation \eqref{eq:common} holds at every prime $\ell\ne p$.
\end{enumerate}
When these conditions hold, every prime divisor of $F(A,B)$ belongs
to $C(F)$ and
\begin{equation}\label{eq:divides}
 |F(A,B)|^{r-1}\ \mid\ |\disc F|.
\end{equation}
If $D$ is regular, an equivalent condition is
\begin{equation}\label{eq:regular}
 |F(A,B)|\ \mid\ \prod_{\ell\in C(F)}\ell .
\end{equation}
\end{thm}

\begin{proof}
Necessity of the valuation condition follows from
Corollary~\ref{cor:neutral}. Conversely that corollary gives the local
conditions away from $p$ at all levels. The point is integral at $p$,
so its local torsor there is crystalline. To check the global
ramification assertion, represent its rational path class by a cocycle
on $G_{\Q}$. At every prime outside $T$, inertia acts trivially on
$U_n$. Local triviality makes the cocycle a coboundary on a decomposition
group, so it is identically one on inertia. For an inertia element
$\tau$ and any $\sigma$, the cocycle identity and triviality of the
action of $\sigma\tau\sigma^{-1}$ show that
$a_{\sigma\tau\sigma^{-1}}=1$. The cocycle is therefore one on the
closed normal subgroup generated by these inertia groups and descends
to $G_{\Q,T}$. This proves sufficiency.

By primitivity each common value $h_\ell$ is nonnegative and
$v_\ell(F(A,B))=r h_\ell$. If $h_\ell>0$, then $B$ is a unit, since
otherwise $A$ is a unit and all factors are units. It follows that
the $\alpha_i$ reduce to $A/B$ and
\[
 v_\ell(\alpha_i-\alpha_j)\ge h_\ell
 \quad(i\ne j),\qquad
 v_\ell(\disc F)\ge r(r-1)h_\ell.
\]
This proves the support claim and \eqref{eq:divides}.

Suppose now that $D$ is regular and $\ell\in C(F)$. For any
$c_0\in\Z_\ell$ lifting the unique root, write
\[
 f(c_0+u)=u^r+d_{r-1}u^{r-1}+\dots+d_1u+d_0.
\]
All the $d_i$ belong to $\ell\Z_\ell$. Regularity forces
$d_0\notin\ell^2\Z_\ell$. In fact, otherwise the local defining
equation is in $(\ell,u)^2$, and its quotient has embedding dimension
two and dimension one. This is the hypersurface regularity criterion
\cite{Liu}. It can be checked in the completed local ring, or by
choosing an integer lift and observing that changing the lift does
not affect $d_0$ modulo $\ell^2$. The translated polynomial is
Eisenstein. Each root has valuation $1/r$ after translation, since
the constant term has valuation one and all the other lower terms at a
root have strictly greater valuation.

If $\ell\mid F(A,B)$ at this prime, $B$ is a unit and we may take
$c_0=A/B$. All factors have valuation $1/r$, so the product has
valuation one. This proves \eqref{eq:regular} under the path condition.
Conversely \eqref{eq:regular} allows only these primes, at which the
same Eisenstein calculation gives the common value. At all remaining
primes the product is a unit and so is each factor.
\end{proof}

\subsection{Consequences for finding rational points}

For a regular boundary one can therefore search for rational points
of this type using the finitely many binary form equations
\[
 F(A,B)=\pm\prod_{\ell\in J}\ell,\qquad J\subseteq C(F).
\]
All solutions are automatically primitive because a common divisor
would contribute an $r$-th power. For $J=\varnothing$ the equations
give the integral points. For a nonempty $J$ each solution gives a
persistent extra point for every odd good prime simultaneously. The
corresponding rational path class may be compared with the integral
ones by ratios of linear factors. In the irreducible case, each of
these equations is a Thue equation of degree at least three and hence
has finitely many solutions \cite{Thue}. The bound
\eqref{eq:divides} also gives a finite list of right sides for
nonregular boundaries, where individual valuations still have to be
tested.

There is a restriction on possible regular examples. A regular finite
horizontal divisor is a disjoint union of normal integral components.
Indeed distinct components cannot meet in a regular local ring, which
is a domain. Each component is finite and dominates the base, hence
meets every fibre. If there are two or more components, $C(F)$ is
empty. Thus an extra point of the kind in Theorem~\ref{thm:own}
requires a single orbit of punctures when the divisor is regular.
In particular one cannot add an extra rational puncture to the cubic
while retaining both regularity and the same mechanism.

\subsection{A simultaneous integrality criterion}

It is useful to vary the coordinates before deciding whether the
failure is a consequence of a poor choice of model. Given rational
coordinates on a generic projective line we take the horizontal closure
of the transformed punctures, with primitive equation, and remove that
closure. The following statement allows the original punctures to be
nonintegral.

\begin{prop}\label{prop:pair}
Suppose the finite punctures are $\alpha_1,\ldots,\alpha_r$ and
$x\in\Q$ is a finite point of the complement. A rational change of
coordinates makes both $\infty$ and $x$ integral in the above sense if
and only if for each finite prime $\ell$ the numbers
\[
 v_\ell(\alpha_i-x)\qquad(1\le i\le r)
\]
are all equal to a common \emph{integer} $n_\ell$.
\end{prop}
\begin{proof}
After the change, use an integral unimodular transformation to send
the image of the first section back to $\infty$. The composite is
$t\mapsto at+c$, with $a\in\Q^\times$ and $c\in\Q$. Each transformed
puncture $\beta_i=a\alpha_i+c$ is integral since the transformed
boundary avoids infinity. Write $y=ax+c$. If $v_\ell(y)\ge0$, including
$y=0$, avoidance of the boundary makes all $\beta_i-y$ units.
If $v_\ell(y)<0$, their valuations all equal $v_\ell(y)$ by the
ultrametric inequality. In both cases subtracting $v_\ell(a)$ gives
the asserted integer.

Conversely, the $n_\ell$ are zero at almost all primes, since the
nonzero algebraic numbers $\alpha_i-x$ are units almost everywhere.
The transformation
\[
 t\longmapsto \frac{t-x}{\prod_\ell\ell^{n_\ell}}
\]
carries the punctures to algebraic units. Their monic equation has
integral rational coefficients and constant term $\pm1$. Both $0$
and $\infty$ avoid its closure.
\end{proof}

The necessity argument works also over each $\Q_\ell$ separately.
Combining the proposition with Theorem~\ref{thm:own} shows that every
nonintegral rational point passing by its own path on a regular
boundary has a local obstruction to simultaneous integrality with
the base. Indeed at a prime dividing $F(A,B)$ the common valuation
for $x=A/B$ is $1/r$. Allowing the coordinates of the base section
to move does not remove this obstruction.

\section{Discriminants under projective changes}\label{sec:disc}

We now allow a general primitive integral binary form $H(T,Z)$ of
degree $r\ge3$ with nonzero discriminant. The normalized form after a
substitution is the unique primitive integral scalar multiple, up to
sign. All claims of minimality below refer to this convention. They
concern the fixed rational projective orbit of the divisor.

\begin{prop}\label{prop:disc}
Suppose $V(H)\subset\PP^1_{\Z}$ is regular. Let $M$ be an integral
matrix representing a rational projective substitution with greatest
common divisor of all four entries equal to one. Write $H_M$ for the
normalized form obtained from $H\circ M$. Then
\[
 |\disc H_M|\ \ge\
 |\disc H|\,|\det M|^{(r-1)(r-2)} .
\]
In particular the absolute discriminant is minimal precisely under
$\operatorname{PGL}_2(\Z)$ substitutions.
\end{prop}

\begin{proof}
Fix $\ell$ and let $e=v_\ell(\det M)$. The elementary divisors over
$\Z_\ell$ are $1,\ell^e$ up to units. Write
\[
 M=P\begin{pmatrix}1&0\\0&\ell^e\end{pmatrix}Q,\qquad
 P,Q\in\operatorname{GL}_2(\Z_\ell).
\]
An invertible integral substitution preserves the ideal generated by
the coefficients, as follows by applying its inverse as well. Hence
we can ignore $Q$ in computing the content. Write
\[
 (H\circ P)(T,Z)=\sum_{i=0}^r c_i T^{r-i}Z^i.
\]
The valuation of the content removed in passing to $H_M$ is
$h=\min_i(v_\ell(c_i)+ie)$. If $e=0$ then $h=0$. Suppose $e>0$.
If $c_0$ is a unit we have $h=0$, and if $c_1$ is a unit we have
$h\le e$. In the remaining case $c_0,c_1$ are divisible by $\ell$.
Then $v_\ell(c_0)=1$, for otherwise the equation in the coordinate
$Z/T$ would lie in the square of the maximal ideal at $[1:0]$.
Here one may reduce $P$ modulo $\ell^2$ and use an integral lift with
determinant prime to $\ell$, so the local regularity assertion follows
directly over $\Z_{(\ell)}$. We obtain $h\le1\le e$ in the remaining
case as well.

For completeness, factor the form into $r$ linear factors over an
algebraic closure, absorbing its scalar in one factor. The discriminant
is, up to sign convention, the product of squared determinants of all
pairs of coefficient rows. Substitution multiplies each determinant
by $\det M$, and scaling the whole form by $c$ multiplies the product
by $c^{2(r-1)}$. Thus
\begin{align*}
 v_\ell(\disc H_M)-v_\ell(\disc H)
 &=r(r-1)e-2(r-1)h\\
 &\ge (r-1)(r-2)e .
\end{align*}
Multiplication over the primes proves the bound. A primitive matrix
of determinant $\pm1$ acts integrally and preserves primitivity.
Every other primitive matrix has positive $e$ somewhere, giving
strict increase since $r>2$.
\end{proof}

The proof uses regularity of the divisor only at the images of the
exceptional projective directions in the special fibres. The numerical
bound records the cost of moving away from a regular model. For
example, at a prime of total collision, sending the collision point
to $[1:0]$ and applying the diagonal substitution with $e=1$ gives
$h=1$ by the Eisenstein calculation. Thus the local lower bound is
attained in that direction. This calculation also explains why a
square factor in a discriminant can coexist with projective
minimality. The square factor can be forced by ramification of a
maximal order.

\section{The cubic and its three global paths}\label{sec:cubic}

We prove the main example and its extensions together. Put
\[
 f_a(t)=t^3-at-a,\quad F_a(T,Z)=T^3-aTZ^2-aZ^3,\quad
 \X_a=\PP^1_{\Z}\setminus V(F_a).
\]
The following hypotheses will remain in force through
Section~\ref{sec:finite} whenever a general parameter is used.
\begin{equation}\label{eq:parameters}
 \begin{gathered}
 a\in\Z,\quad |a|>1,\quad a\equiv 5\pmod9,\quad 4a-27<0,\\
 |a|\ \text{and}\ |4a-27|\ \text{are squarefree}.
 \end{gathered}
\end{equation}
They include $a=5$. Negative values will give the infinite family.
The term $-a(t+1)$ serves two purposes. It makes the fibre over
every prime of $a$ totally ramified, and it makes $1+\alpha$ a unit
for any root $\alpha$.

\subsection{The boundary order}

\begin{lem}\label{lem:order}
The polynomial $f_a$ is irreducible of discriminant $a^2(4a-27)$.
For $E=\Q(\alpha)$ one has $\OO_E=\Z[\alpha]$ and signature $(1,1)$.
The divisor $V(F_a)$ is regular and irreducible. Its primes of total
collision are precisely the primes dividing $a$.
\end{lem}
\begin{proof}
At each $\ell\mid a$ the polynomial is Eisenstein. This gives
irreducibility and a unique prime in the order above $\ell$ with
maximal ideal $(\ell,\alpha)$ locally. The relation
\begin{equation}\label{eq:relation}
 \alpha^3=a(1+\alpha)
\end{equation}
shows there that $\ell$ is a unit times $\alpha^3$, since $a/\ell$
and $1+\alpha$ are local units. The maximal ideal is principal. This
one-dimensional local domain is a discrete valuation ring.

The discriminant formula for a depressed cubic $t^3+bt+c$ gives
$-4b^3-27c^2=a^2(4a-27)$, also obtained from the resultant with
$3t^2-a$. Since $\gcd(a,4a-27)=\gcd(a,27)=1$, no prime outside $a$
occurs to exponent two or more. The index-discriminant formula
\cite{Neukirch} rules out a nonmaximal order at any such prime. This
proves maximality, and the negative discriminant gives exactly one real
embedding and one conjugate pair of complex embeddings. The boundary
is $\Spec\OO_E$ by the monic equation.

Every prime of $a$ has special equation $t^3=0$. Conversely a prime
with one geometric point of support would, by the translated
Eisenstein argument of Theorem~\ref{thm:own}, give discriminant
valuation at least two. Only primes of $a$ can do this.
\end{proof}

For $a=5$ the discriminant is $-175=-5^2\cdot7$. The complete bad
fibre calculation is
\[
 f_5(t)\equiv t^3\pmod5,\qquad
 f_5(t)\equiv(t-2)^2(t+4)\pmod7 .
\]
At $7$ one simple point remains apart from the double root. In
particular both fibres are nonreduced, and only the first has a
single point of support. The prime $3$ is good for every parameter
in \eqref{eq:parameters}.

\subsection{Local representatives and the global class}

The three rational points of interest have boundary values
\[
\begin{array}{c|c|r}
 x &[A:B]& F_a(A,B)\\ \hline
 \infty &[1:0]&1\\
 -1&[-1:1]&-1\\
 0&[0:1]&-a
\end{array}
\]
Thus $\infty$ and $-1$ are integral and $0$ is integral exactly away
from the primes of $a$. For any good odd $p$, use $T$ consisting of
$p$ and the prime divisors of $a(4a-27)$. At a prime of $a$ the
three valuations of the roots are $1/3$. By
Corollary~\ref{cor:neutral} the local class of $0$ agrees with the
class of $\infty$ at all depths. At other finite primes the point
$0$ itself supplies the integral representative. This includes $p$.
The descent argument of Theorem~\ref{thm:own} proves
\begin{equation}\label{eq:lower}
 \{\infty,-1,0\}\subseteq L_n(\X_a,\infty,p)\qquad(n\ge1).
\end{equation}
The global class used for $0$ is formed from $0$ on the generic curve.
We never need to glue the different local representatives to a
section of the model.

The common value $1/3$ at each prime of $a$ violates
Proposition~\ref{prop:pair}. Proposition~\ref{prop:disc} applies by
Lemma~\ref{lem:order}. Together these prove Theorem~\ref{thm:min}
and its analogue with absolute discriminant $|a^2(4a-27)|$.

\subsection{Separation at the coefficient prime}

Let $\alpha_1$ be the real root and $\alpha_2,\alpha_3$ the nonreal
pair. Put $\rho=\alpha_1/\alpha_2$. If $a=5$, the real root is
positive and
\[
 \alpha_1^3=5(1+\alpha_1)>5=\alpha_1|\alpha_2|^2.
\]
If $a<0$ then $-1<\alpha_1<0$ by the signs at $-1,0$, and
$|\alpha_2|^2=|a|/|\alpha_1|>1$. These cases exhaust
\eqref{eq:parameters}. In either case $|\rho|\ne1$ at the chosen
complex embedding. The three values of $g_{12}$ are
\begin{equation}\label{eq:rho}
 g_{12}(\infty)=1,\qquad g_{12}(0)=\rho,\qquad
 g_{12}(-1)=\frac{1+\alpha_1}{1+\alpha_2}=\rho^3 .
\end{equation}
No quotient of two of these distinct values is a root of unity.

In a finite extension $K$ of $\Q_p$, the kernel on $K^\times$ of
the Kummer map to $H^1(G_K,\Q_p(1))$ is exactly its torsion subgroup.
Indeed the valuation detects the uniformizer factor and the logarithm
identifies an open subgroup of the units with a lattice in $K$.
Rationalizing kills the finite torsion and is injective on this
lattice \cite{SerreLocal,BK}. A non-root of unity in a number field
cannot map to a root of unity under an embedding of fields. Restricting
to a splitting field at $p$ and applying \eqref{eq:rho} therefore
separates the three local classes. Projection to depth one gives
separation at every higher depth.

In additive notation the global classes at depth one satisfy
\begin{equation}\label{eq:triple}
 j_1(-1)=3j_1(0).
\end{equation}
Indeed the identity of ratios in \eqref{eq:rho} holds for every
pair of punctures, and restriction to a splitting field is injective
at level one. The same identity holds locally. The scalar $3$ remains
invertible in $\Q_3$, a fact that will distinguish the unipotent test
from a finite covering test.

\section{Descent of the global unit conditions}\label{sec:global}

Our next goal is an upper bound valid for every class that can witness
membership at depth one. An elementary observation explains why the
simplest global unit test would give no bound for these cubics. A
rational unit on $X_a$ has divisor supported on the three punctures.
Galois invariance makes all three coefficients equal and degree zero
forces each to vanish. The function is constant. Passing to a splitting
field supplies two independent coordinates and a nontrivial descent
condition.

\subsection{A Kummer calculation over number fields}

Let $M$ be a number field, $\Sigma$ a finite set of finite places
containing those over $p$, and $\OO_{M,\Sigma}$ the ring of
$\Sigma$-integers. A class in $H^1(G_M,\Q_p(1))$ unramified outside
$\Sigma$ belongs to
\begin{equation}\label{eq:kummer}
 \OO_{M,\Sigma}^{\times}\otimes_{\Z}\Q_p .
\end{equation}
If its local valuations at the places of $\Sigma$ all vanish, it
belongs to $\OO_M^\times\otimes_{\Z}\Q_p$.

Here are details of the limit involved in this assertion. On
$\Spec\OO_{M,\Sigma}$ the finite Kummer sequences give
\[
 0\to \OO_{M,\Sigma}^{\times}/(\OO_{M,\Sigma}^{\times})^{p^s}
 \to H^1_{\mathrm{\acute et}}(\OO_{M,\Sigma},\mu_{p^s})
 \to \Cl(\OO_{M,\Sigma})[p^s]\to0 .
\]
The middle term computes degree-one unramified-outside-$\Sigma$
Galois cohomology with these coefficients via finite torsors.
The transition on the last term is multiplication by $p$. Its inverse
limit vanishes because the class group is finite. The unit quotients
have surjective transitions, and finite generation identifies their
limit after inverting $p$ with \eqref{eq:kummer}. The degree-zero
finite groups satisfy the Mittag--Leffler condition, so passage to
continuous cohomology gives the same degree-one limit. Equivalently,
one can first scale a continuous rational cocycle to the lattice, using
compactness. The unit assertion follows from the kernel of the valuation
map on $\Sigma$-units after tensoring. These are the usual Kummer and
class group calculations \cite{NSW,Neukirch}. At $p$ the finite
Bloch--Kato subspace for $\Q_p(1)$ is the rationalized unit subspace
\cite{BK}. For a witness of a point we can also read off that condition
directly from the point.

\subsection{Equivariant differences}

Let $M$ now be the splitting field of $f_a$ over $\Q$. Given
$c\in\Sel^1(\X_a)$, restrict to $M$ and push out along every $g_{ij}$,
writing $c_{ij}$ for the resulting classes and $c_{ii}=0$. They satisfy
\[
 c_{ij}+c_{jk}=c_{ik},\qquad
 \sigma c_{ij}=c_{\sigma i,\sigma j}\quad
 (\sigma\in\Gal(M/\Q)).
\]
The first identity comes from multiplication of functions and the
second from the global origin of $c$. Unramifiedness holds outside
a finite set containing all places over $T$ and the ramified places.
At $\ell\ne p$ the restriction of each local class is neutral.
At $p$ the crystalline condition survives restriction and pushout,
so the preceding unit calculation applies. In particular if $c$
witnesses a local integral point, the values of all the ratios are
units in primitive coordinates at every place above $p$. Different
embeddings merely permute the factors. We obtain
\[
 c_{ij}\in\OO_M^\times\otimes\Q_p .
\]

Define $c_i=\frac13\sum_j c_{ij}$. Then $c_{ij}=c_i-c_j$ and
$\sigma c_i=c_{\sigma i}$. The invariants in
$\OO_M^\times\otimes\Q_p$ under the stabilizer of $\alpha_i$ equal
$\OO_{\Q(\alpha_i)}^\times\otimes\Q_p$. To see the nontrivial inclusion,
apply the norm to an invariant and divide by the order of the
stabilizer. In the tensor space the composite is the identity on
invariants. This reasoning uses a field of characteristic zero and
is valid at $p=3$.

By the signature in Lemma~\ref{lem:order}, Dirichlet's unit theorem
gives rank one for each of the three cubic fields. The norm of
$1+\alpha_i$ is $-f_a(-1)=1$, and this unit has infinite order by
its real conjugate. It therefore spans the rationalized unit group.
Transitivity and equivariance give a single $\lambda\in\Q_p$ with
\begin{equation}\label{eq:line}
 c_{ij}=\lambda\left([1+\alpha_i]-[1+\alpha_j]\right),
\end{equation}
where square brackets denote Kummer classes in additive notation.

\begin{prop}\label{prop:line}
At every odd good $p$ the depth-one Selmer space for $\X_a$ is a
one-dimensional vector space, spanned by $j_1(-1)$. Its localization
at $p$ is injective.
\end{prop}
\begin{proof}
The conditions are linear at this depth by Corollary~\ref{cor:neutral}
and the crystalline condition. Restriction over $M$ is injective by
corestriction, and the ratios are coordinates by \eqref{eq:split}.
Equation \eqref{eq:line} therefore bounds the dimension by one. The
point $-1$ supplies the indicated class and \eqref{eq:rho} proves its
local nonvanishing.
\end{proof}

This dimension agrees with the general calculation for affine curves
in \cite[\S4]{LLM}. In the cubic the geometric boundary has three
points, comprising one real point and one nonreal pair with one closed
point over $\Q$. The compactification has genus zero. The local
crystalline dimension is two and the relevant global dimension is one.
For the exact locus we need the direction of the line in these local
coordinates. The relation \eqref{eq:relation} determines it explicitly.

\section{An exact calculation on three residue discs}\label{sec:discs}

Set $p=3$ and put
\[
 R=\Z_3[u]/(u^3-au-a),\qquad A=R\otimes_{\Z_3}\Q_3.
\]
We denote the image of $u$ by $\alpha$, compatible with
$R=\OO_E\otimes\Z_3$. The polynomial modulo three is $t^3+t+1$.
It has the unique rational root $1$ and derivative $1$. More explicitly,
\[
 t^3+t+1=(t-1)(t^2+t+2)\quad\text{in }\F_3[t].
\]
Hence $R$ is finite \'etale, with reduction $\F_3\times\F_9$.
Every $v\in R^\times$ has $v^8\in1+3R$. Define
\[
 \log v=\frac18\sum_{j\ge1}\frac{(-1)^{j+1}}j(v^8-1)^j
 \in3R .
\]
This is the logarithm on each unramified factor. On $1+3R$ it
agrees with the ordinary logarithm by the power series identities.

\subsection{A single scalar equation}

If $z\in\X_a(\Z_3)$, use the primitive representative $(z,1)$ on
the finite integral chart and $(1,1/z)$ when $v_3(z)<0$ or
$z=\infty$. Write
\[
 V(z)=
 \begin{cases}
 z-\alpha & z\in\Z_3,\\
 1-\alpha/z & z\notin\Z_3,
 \end{cases}
 \qquad 1/\infty=0.
\]
These elements are units since their norms are units.
Changing the primitive pair multiplies $V$ by a scalar unit.
We claim that
\begin{equation}\label{eq:log}
 z\in L_1
 \quad\Longleftrightarrow\quad
 \log V(z)\in\Q_3\cdot1+\Q_3\cdot\log\alpha .
\end{equation}

Indeed embed the splitting field in a finite extension of $\Q_3$
and take the three components of $A$ there. The differences of their
logarithms are the logarithms of $g_{ij}(z)$. By
Proposition~\ref{prop:line} these must agree with a common multiple
of the corresponding differences of $\log(1+\alpha_i)$. By
\eqref{eq:relation}, the latter differences are three times the
differences of $\log\alpha_i$. The remaining vector has all components
equal. It is a scalar over $\Q_3$, since the components are Galois
equivariant. This proves necessity. Conversely the displayed span
condition gives agreement with a multiple of the localized class of
$-1$ on every ratio. The valuation coordinates are all zero. On local
units the logarithm is injective after rationalization, and restriction
is injective in degree one. The same multiple of the global Selmer
class therefore witnesses $z$. This proves \eqref{eq:log}.

The following congruence determines a primitive linear form
annihilating the plane in \eqref{eq:log}. Multiplying out with
$\alpha^3=a(\alpha+1)$ gives
\begin{align*}
 \alpha^8
 &=a^2(\alpha^4+2\alpha^3+\alpha^2)\\
 &=(a^3+a^2)\alpha^2+3a^3\alpha+2a^3 .
\end{align*}
For $a=5$ the three coefficients in descending order are
$150,375,250$. For all parameters \eqref{eq:parameters} the expression
is unchanged modulo $9R$. Terms of degree at least two in the
logarithm of $1+3u$ lie in $9R$. Thus, writing
\begin{equation}\label{eq:coeff}
 b_0+b_1\alpha+b_2\alpha^2=\frac{8\log\alpha}{3}
 \equiv\frac{\alpha^8-1}{3}
 \equiv 2+2\alpha+2\alpha^2\pmod{3R},
\end{equation}
we see that both $b_1,b_2$ are units. In particular
$1,\log\alpha$ are linearly independent. Set
\[
 \Lambda(x_0+x_1\alpha+x_2\alpha^2)=b_2x_1-b_1x_2,\qquad
 \Psi(z)=\Lambda(\log V(z)).
\]
The linear form is integral and its kernel in $A$ equals the plane
of \eqref{eq:log}. The scalar ambiguity in $V$ disappears. We have
proved that $L_1$ is exactly the zero set of $\Psi$ on the indicated
open integral domain.

\subsection{Slopes and the absence of further zeros}

Of the four points of $\PP^1(\F_3)$ only $1$ is removed. Each of the
three remaining residue discs contains a known zero by \eqref{eq:lower}.
Choose its center $z_0$ from $0,-1,\infty$. On the disc use
$h=z-z_0$ for a finite center and $h=1/z$ at infinity. Then
$h\in3\Z_3$, and
\[
 \frac{V(z)}{V(z_0)}=1+hB .
\]
The following table gives the exact slopes. The entries follow from
$\alpha^{-1}=(\alpha^2-a)/a$ and
$(1+\alpha)^{-1}=\alpha^2-\alpha+1-a$.
\[
\begin{array}{c|c|c|c}
 z_0 & B & \Lambda(B)&\Lambda(B)\bmod3\\ \hline
 0&-1/\alpha & b_1/a &1\\
 -1&-1/(1+\alpha)&b_1+b_2&1\\
 \infty&-\alpha&-b_2&1
\end{array}
\]
For example the inverse of $1+\alpha$ is obtained by multiplying
the proposed polynomial by $1+\alpha$, which gives
$\alpha^3-a\alpha+1-a=1$. These identities account for the signs
in both finite charts.

\begin{lem}\label{lem:disc}
On each of the three discs the map $h\mapsto\Psi(z(h))$ is a
bijective isometry from $3\Z_3$ to $3\Z_3$ for the $3$-adic metric.
\end{lem}
\begin{proof}
For distinct $h,k\in3\Z_3$ write $C=B/(1+kB)$. The difference of
the two function values is
$\Lambda(\log(1+(h-k)C))$. Dividing by $h-k$ gives
\[
 \Lambda(C)+
 \sum_{j\ge2}\frac{(-1)^{j+1}(h-k)^{j-1}}{j}\Lambda(C^j)
 \equiv\Lambda(B)\equiv1\pmod3 .
\]
In fact $C\equiv B\bmod 3R$, and $j-1-v_3(j)\ge1$ for all $j\ge2$,
with the bound tending to infinity. This proves preservation of
distances. The induced map on each finite quotient
$3\Z_3/3^s\Z_3$ is injective and hence bijective. Compatible inverse
images and completeness give surjectivity.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Every allowed disc has one known zero and at most one by
Lemma~\ref{lem:disc}. Thus $L_1=\{\infty,-1,0\}$. The inclusions
\eqref{eq:nested} and \eqref{eq:lower} prove equality at every
positive depth. Every global integral point occurs in this set.
Equation \eqref{eq:integral} excludes $0$ and retains the other two.
The boundary and separation assertions were proved in
Section~\ref{sec:cubic}. This argument proves the same equalities for
all $a$ satisfying \eqref{eq:parameters}.
\end{proof}

The computation is an exact zero count. Only the congruence of
\eqref{eq:coeff} is needed, since the higher terms in the difference
quotient have strictly positive valuation. In particular there is
no assumption that a finite list of approximations to logarithms
determines equality of arbitrary $3$-adic numbers.

\subsection{A consequence for binary cubic equations}

Combining the zero count with Theorem~\ref{thm:own} yields a uniform
family of solutions to a collection of Thue equations. In primitive
projective coordinates,
\[
 \left\{[A:B]: |A^3-aAB^2-aB^3|\mid |a|\right\}
 =\{[1:0],[-1:1],[0:1]\}.
\]
Indeed each pair on the left is integral at $3$, and the primes of
total collision are exactly the primes of $a$. Thus its own global
path belongs to the Selmer set and its $3$-adic coordinate is one of
the three listed above. Conversely all three values divide $|a|$.
In particular no nontrivial proper divisor of $|a|$ occurs as the
absolute value of the form when $|a|$ is composite. This consequence
can also be proved using the descent of units in the cubic field
directly, as follows.

Suppose $d=|F_a(A,B)|$ divides $|a|$ and put $w=A-\alpha B$.
At each prime $\ell\mid d$, the unique prime $\mathfrak l$ of $E$
over $\ell$ satisfies $(\ell)=\mathfrak l^3$. The norm of $w$ has
valuation one there, so $(w)^3=(d)$ by unique ideal factorization.
It follows that $w^3/d$ is a unit. Its logarithm at $3$ is a multiple
of $\log(1+\alpha)$ by the rank-one calculation. Taking $\Lambda$
annihilates this logarithm and the scalar $\log d$, hence
$\Lambda(\log w)=0$. Lemma~\ref{lem:disc} gives the same three
projective solutions. This second argument verifies the arithmetic
part of the point count independently of the global Selmer formalism.

\section{A positive-density family}\label{sec:family}

\begin{thm}\label{thm:family}
Among positive integers $m$ the conditions
\[
 m\equiv4\pmod9,\qquad m\ \text{and}\ 4m+27\ \text{squarefree}
\]
hold with natural density
\[
 \delta=\frac19\cdot\frac34
             \prod_{\ell\ge5\ {\rm prime}}(1-2/\ell^2)>0 .
\]
With $a=-m$ each such $m$ gives a regular irreducible boundary,
unique discriminant minimality as in Theorem~\ref{thm:min}, and the
exact loci of Theorem~\ref{thm:main} at $3$. The generic opens are
pairwise nonisomorphic over $\Q$. One may require $0$ to fail
integrality at every member of any given finite set of primes other
than $3$, still obtaining infinitely many parameters.
\end{thm}
\begin{proof}
At $2$ the second expression is odd, so only $m\equiv0\bmod4$
is excluded. At $3$ the prescribed residue gives no square
divisibility in either expression. For each $\ell\ge5$ the two
forbidden classes modulo $\ell^2$ are $0$ and $-27/4$ and are
distinct. Up to any cutoff $Y\ge5$ the density is the finite product
by the Chinese remainder theorem.

For $m\le N$ a square divisor omitted by the cutoff must be the
square of a prime at most $\sqrt{4N+27}$. The number of $m$ affected
is bounded by
\[
 \sum_{Y<\ell\le\sqrt{4N+27}}2(N/\ell^2+1)
 \ll N/Y+\sqrt N .
\]
This estimate remains true on replacing the primes by all integers
in the upper bound. First letting $N$ tend to infinity, then $Y$,
proves the density formula. The product is positive by convergence
of the sum of the omitted proportions. Prescribing
$m\equiv\ell\bmod\ell^2$ at a finite set of primes $\ell\ne3$
retains one admissible class at each such prime, including $2$.
The same argument gives positive density with these extra restrictions.

The parameters satisfy \eqref{eq:parameters}. In particular $m>1$.
The results of Sections~\ref{sec:cubic}--\ref{sec:discs} apply.
An isomorphism between generic opens extends to their smooth
projective compactifications by the extension theorem for smooth
curves \cite{Liu}, carrying the missing closed point to the missing
closed point. The cubic residue fields would be isomorphic. Their
discriminants $-m^2(4m+27)$ are distinct, since the orders are maximal
and the absolute values strictly increase. This proves the assertion.
\end{proof}

For example $m=13$ gives $4m+27=79$ and $f_{-13}(t)=t^3+13t+13$.
For a composite example $m=22$ gives $4m+27=115=5\cdot23$.
Its point $0$ meets the boundary at both $2$ and $11$, with common
valuation $1/3$ at each. The good prime $3$ and all three discs in
the zero count are unchanged. The positive density here is measured
in the stated one-parameter family. No density among all cubic
fields is inferred.

\section{Finite abelian descent at three}\label{sec:finite}

For a smooth curve $X/\Q$ and a finite commutative group scheme $H$
over $\Q$, let $P\to X$ be an $H$-torsor. A tuple of local points
survives this test if the classes of their fibres are localizations
of one element of $H^1(\Q,H)$. Equivalently one twist has lifts at
all places, with the choice of sign in the twisting convention
immaterial. We use the usual finite descent formalism
\cite{Stoll,HarariStix,BKL}. For the integral problem we require
$x_\ell\in\X(\Z_\ell)$ at every finite prime. The arguments below
use only these finite places. They remain valid when also imposing
the usual modified real condition, since the lower bounds come from
diagonal rational points.

Write $\mathcal D_{\rm ab}(\X)$ for the set of such integral adelic
tuples surviving every finite abelian descent test on $X$. For a single
torsor $P$ use $\mathcal D_P(\X)$, and let $\operatorname{pr}_3$
denote projection to the factor at $3$. These are tests on the generic
curve with an integral restriction on the adelic points. In particular
we do not require the torsor to be \'etale on an integral model at
primes dividing its degree.

\begin{thm}\label{thm:finite}
For every $a$ in \eqref{eq:parameters}, let $P_a$ denote the restriction
over $X_a$ of the plane curve $W^3=F_a(T,Z)$ with its projection to
$[T:Z]$. Then
\begin{align*}
 \operatorname{pr}_3\mathcal D_{\rm ab}(\X_a)
 &=\{\infty,-1\}\\
 &=L_n(\X_a,\infty,3)\cap\operatorname{pr}_3\mathcal D_{P_a}(\X_a)
 \qquad(n\ge1).
\end{align*}
The first equality already holds using $P_a$ together with a sequence
of abelian torsors of $3$-power order.
\end{thm}

\subsection{The homogeneous cover}

We first give a test valid for all the binary forms of
Section~\ref{sec:regular}. The equation $W^r=F(T,Z)$ defines a finite
\'etale $\mu_r$-torsor on the generic complement. On each affine chart
it is the extraction of an $r$-th root of a unit, and on their
intersection one divides $W$ by the same transition scalar as the
homogeneous coordinates. Equivalently, changing the representative of
$[A:B]$ multiplies $F(A,B)$ by an $r$-th power. Thus its fibre class is
well-defined in $\Q_\ell^\times/\Q_\ell^{\times r}$. Over the algebraic
closure the order at a simple puncture is one, so the generic radical
has degree $r$ by the valuation there. This also verifies geometric
connectedness.

Suppose an integral tuple survives this torsor. The twisting class can
be represented by $d\in\Q^\times$ by Kummer theory. At every finite
place $F(A_\ell,B_\ell)$ is a unit in primitive coordinates. Hence
$r\mid v_\ell(d)$ everywhere. Unique factorization gives
$d\in\{\pm1\}\Q^{\times r}$. For odd $r$ the sign is absorbed, and at
every prime the local boundary value must itself be an $r$-th power.

For the cubic, $F_a(0,1)=-a\equiv4\bmod9$. Every cube of a $3$-adic
unit is $\pm1$ modulo $9$, by writing the unit as $\pm1+3u$ and
expanding. Consequently no integral tuple surviving $P_a$ has
$3$-coordinate $0$. The two integral points survive by diagonality.
This proves the second equality in Theorem~\ref{thm:finite}.
Testing just one prime would not force the twisting class to have the indicated
global form. The valuation restrictions at all primes are the key
to the argument.

\subsection{A tower of multiplicative tests}

We next prove that the projection of the full finite abelian descent
set lies in the zero set of $\Psi$, without assuming beforehand that
it belongs to a Chabauty--Kim locus. Consider the morphism
\[
 H:X_a\longrightarrow \Res_{E/\Q}\Gm,\qquad
 [A:B]\longmapsto \frac{(A-\alpha B)^3}{F_a(A,B)}.
\]
The quotient has degree zero and is a unit on the open curve over $E$.
It has norm one. For each $s\ge1$ pull back the $N=3^s$ power map on
the restriction of scalars along $H$. This is a finite \'etale torsor
under $\Res_{E/\Q}\mu_N$. Geometric connectedness is unnecessary in
the torsor definition. Alternatively one may use the torsor extracting
roots of the individual components after base change and apply
restriction of scalars. By Shapiro's lemma and Kummer theory its
twisting classes belong to $E^\times/E^{\times N}$ \cite{NSW}.

If a tuple survives this test, there exists $u_s\in E^\times$ such
that at every finite prime $\ell$
\begin{equation}\label{eq:twist}
 H(x_\ell)\in u_s(E\otimes\Q_\ell)^{\times N}.
\end{equation}
All components of $H(x_\ell)$ are units. This follows directly from
primitivity and the norm condition on $A_\ell-\alpha B_\ell$.
In particular the valuations of $u_s$ at all finite places of $E$ are
multiples of $N$, so
\[
 (u_s)=\mathfrak a_s^N .
\]
Let $h_E$ be the class number of $E$. Writing
$\mathfrak a_s^{h_E}=(v_s)$ gives
$u_s^{h_E}=\eps_s v_s^N$ for a global unit $\eps_s$.
This fixed exponent works for every $s$. No compatibility of the
chosen twists as $s$ varies is necessary.

At $\ell=3$, writing $z=x_3$ and combining this with
\eqref{eq:twist}, we find
\[
 H(z)^{h_E}=\eps_s w_s^N,\qquad w_s\in R^\times.
\]
The assertion about $w_s$ follows from valuations in the two field
factors. Apply $\Lambda\log$. Since all global units span a
one-dimensional rationalized space generated by $1+\alpha$, we have
$\Lambda(\log\eps_s)=0$. Further,
\[
 \Lambda(\log H(z))=3\Psi(z)
\]
because the denominator is a scalar unit. We conclude that
\[
 3h_E\Psi(z)\in3^{s+1}\Z_3\qquad\text{for every }s.
\]
The intersection of these ideals is zero. Hence $\Psi(z)=0$, and
Lemma~\ref{lem:disc} leaves only the three centers. The homogeneous
cover excludes $0$. Every diagonal integral point survives all finite
torsors, proving Theorem~\ref{thm:finite}.

\subsection{What is lost in rational cohomology}

The two descent arguments can be compared on the geometric open
curve. Its ordinary units modulo constants account for the free
part of the ratio calculation after splitting. Over $\Q$, the
puncture is one closed point of degree three. The localization
sequence for the divisor class group gives
\[
 \Z[D_{\Q}]\longrightarrow\operatorname{Pic}(\PP^1_\Q)
 \longrightarrow\operatorname{Pic}(X_a)\longrightarrow0 ,
\]
where the first group denotes the free group on the one closed
point. Its generator maps to degree three, so
$\operatorname{Pic}(X_a)\simeq\Z/3\Z$. The section $F_a$ trivializes
$\OO(3)$ on the complement. Taking its cube root in $\OO(1)$ is
exactly the homogeneous cover above. Its line bundle generates this
finite Picard group, up to duality convention. In particular the
cover contains information that is invisible in rationalized
multiplicative cohomology.

There is also a direct local description. At any $\ell\mid a$ the
valuation of $F_a(0,1)$ equals one, while an integral point gives
valuation zero. These differ modulo three before rationalization. At
the same time every ratio of the three linear factors has valuation
zero. The unipotent path torsor discards the common fractional value
even at infinite depth, by Proposition~\ref{prop:local}. The finite
test compares a single global twist with all integral local coordinates.
It detects a discrepancy at the chosen good prime even though the
candidate itself is integral there.

\section{Models with a rational puncture}\label{sec:units}

The cubic provides an obstruction that persists even on a regular
minimal boundary. We next study examples with more flexibility in
the choice of the model. Suppose $G(v)\in\Z[v]$ has degree $d\ge2$,
constant term $1$, and no repeated roots in characteristic zero. Put
\[
 \Y(G)=\Spec\Z[v,1/G(v)],\qquad b=0 .
\]
The horizontal boundary includes infinity in the $v$-coordinate. In
the reciprocal coordinate $t=1/v$ its equation is
$t^{d+1}G(1/t)=0$, monic with a simple root at $0$ and $d$ further
distinct geometric roots. Thus the model satisfies the genus-zero
definition. The condition of a rational puncture allows us to obtain
strong upper bounds from individual units.

\begin{lem}\label{lem:unit}
For any model under consideration let $u\in\OO(\X)^\times$ with
$u(b)=1$. For every $z\in L_n$ at an odd good prime $p$ one has
\[
 u(z)\in\mu_{p-1}\subset\Q_p^\times .
\]
\end{lem}
\begin{proof}
The pointed function induces a morphism to $\Gm$ and hence a map
from $U_1$ to $\Q_p(1)$. For a global witnessing class the pushout
is a rationalized $T$-unit class by \eqref{eq:kummer} over $\Q$.
The local conditions away from $p$ imply valuation zero at every
such place, and at $p$ the value $u(z)$ is also a unit. Thus the
global class belongs to $\Z^\times\otimes\Q_p=0$. The kernel of local
Kummer theory on $\Z_p^\times$ consists exactly of its torsion, which
is $\mu_{p-1}$ for odd $p$.
\end{proof}

\begin{lem}\label{lem:real}
Suppose $G$ has a real root $\eta>M>0$. Distinct rational points of
the generic open with $v$-coordinates in $[0,M]$ have distinct local
classes at depth one at any coefficient prime $p$.
\end{lem}
\begin{proof}
Choose an embedding of $\Q(\eta)$ into a finite extension of $\Q_p$.
The function $1-v/\eta$ is a unit over this extension on the generic
open and takes value $1$ at $0$. For two distinct coordinates in the
stated interval the quotient of its values is positive real and
different from $1$ in the original real embedding. It is therefore
not a root of unity. Local Kummer theory after restriction distinguishes
the two points.
\end{proof}

\subsection{Denominators of rational points}

Write $G(v)=1+\sum_{i=1}^d c_i v^i$ and let $M$ be the largest
positive integer satisfying $M^i\mid c_i$ for every $i$. Zero
coefficients impose no constraint. Set $H(w)=G(w/M)\in\Z[w]$.
Then $\Y(G)$ and $\Y(H)$ are generically isomorphic by $w=Mv$.
For a good prime $p$ of $\Y(G)$ one has $p\nmid c_d$ because otherwise
the reciprocal boundary has a multiple root at zero. Thus $p\nmid M$
and this pointed isomorphism is integral at $p$.

\begin{prop}\label{prop:saturation}
For $x\in\Q$ on the generic open, the following are equivalent.
\begin{enumerate}
\item $x$ is integral at $p$ and its own rational path is a Selmer
class at some positive depth.
\item $Mx\in\Z$ and $G(x)=\pm1$.
\item The corresponding point on $\Y(H)$ is integral.
\end{enumerate}
When these hold, the path classes work at all depths, for every good
odd prime of $\Y(G)$. There are at most $2d$ rational points of this
type.
\end{prop}
\begin{proof}
Factor $G(v)=\prod_i(1-\beta_i v)$, where the $\beta_i$ are the
nonzero roots of the reciprocal boundary polynomial. For the point
with reciprocal coordinates $[1:x]$ the linear factors take values
$1$ and $1-\beta_i x$. The factor $1$ comes from the root zero.
Consequently the common valuation condition is that all
$1-\beta_i x$ be units. This is also true at $p$ by integrality.
In particular every $\beta_i x$ is integral and the rational product
$G(x)$ is a unit everywhere. Conversely integrality of all
$\beta_i x$ and the product-unit condition imply the required
individual unit conditions.

For clarity, at a prime $\ell$ put
$s_\ell=\min_i v_\ell(\beta_i)$. Then
\[
 s_\ell=\min_{1\le i\le d}\frac{v_\ell(c_i)}{i}.
\]
Indeed each elementary symmetric product of length $i$ has valuation
at least $i s_\ell$. If exactly $k$ of the roots have minimal
valuation, the product of those $k$ is the unique term with minimal
valuation in the $k$-th elementary symmetric sum. Hence equality
holds for $i=k$. It follows that
$v_\ell(M)=\lfloor s_\ell\rfloor$. Since $v_\ell(x)$ is integral
for $x\ne0$, the inequalities at all primes are equivalent to
$Mx\in\Z$. The case $x=0$ is immediate. This proves the equivalences
by Theorem~\ref{thm:own} and the equation defining $H$. The two
polynomials $G-1$ and $G+1$ each have degree $d$, giving the count.
\end{proof}

The proposition has an important limitation. It characterizes a
specific rational witness. A global class with the right localization
can exist even if the rational point's own class fails away from $p$.
We will give an explicit instance at the end of this section.

\subsection{The three-puncture quadratic example}

Consider
\[
 \X=\Spec\Z[s,(1+8s-16s^2)^{-1}],\qquad b=0 .
\]
Its boundary in the reciprocal coordinate has polynomial
$t(t^2+8t-16)$. Its discriminant is $128\cdot16^2=2^{15}$.
All odd primes are good. In the common coordinate $v=2s$ define
\[
 G(v)=1+4v-4v^2,\qquad H(w)=1+2w-w^2,\qquad w=2v .
\]
The integral points on $\Y(G)$ are $v=0,1$, since $G(v)$ is $1$
modulo four for integer $v$ and $G(v)=1$ gives just these two
values. On $\X$ only $s=0$ is integral. By
Corollary~\ref{cor:comparison} both points survive on $\X$ at every
depth for every odd $p$.

At $p=3$, Lemma~\ref{lem:unit} implies $G(v)=\pm1$.
Since $G(v)=2-(2v-1)^2$, the negative choice requires a square root
of $3$ in $\Q_3$, impossible by valuation. This proves
\[
 \X(\Z)=\{0\},\qquad L_n(\X,0,3)=\{0,1/2\}
 \quad(n\ge1).
\]
The larger real root of $G$ is $(1+\sqrt2)/2>1$, so
Lemma~\ref{lem:real} separates the classes for every odd $p$.
The factor four in $w=4s$ also illustrates
Proposition~\ref{prop:saturation}. The maximal integer there for the
polynomial in $s$ is four, and $H(w)=1$ gives $w=0,2$.

There is a second way to see the lower bound in this example. On the
auxiliary model $\Y(H)$ the two points $w=0,2$ have the same smooth
reduction at $2$. Theorem 0.1 of Kim and Tamagawa \cite{KT} gives
neutrality of the prime-to-$2$ geometric path torsor modulo each
derived step. To pass to $U_n(\Q_p)$ for odd $p$, the image of the
geometric fundamental group is compact in a unipotent matrix group.
It preserves a lattice, for example the span of the translates of
any lattice, bounded by compactness. Reduction modulo $p$ then gives
a finite group of unipotent matrices, a $p$-group by Cauchy's theorem.
The congruence kernel is pro-$p$. The image is therefore pro-$p$ and
has finite derived length by nilpotence of $U_n$. The map factors
through one of the stated prime-to-$2$ solvable quotients. Pushing
forward a fixed path supplies a fixed unipotent path. Away from $2$
the coordinates are related by units. This establishes the same
local comparison without using central-layer vanishing. For the cubic,
the simultaneous coordinate obstruction prevents this particular
argument using two integral points of another projective-line model.

\subsection{When the global class comes from elsewhere}

For a quadratic $G$ with $G(0)=1$, irreducible over $\Q$ and split
over a real quadratic field $K$, the depth-one formula at every
odd good prime is
\begin{equation}\label{eq:quad}
 L_1(\Y(G),0,p)=\{z\in\Z_p:G(z)\in\mu_{p-1}\}.
\end{equation}
To prove it, write $G(v)=(1-\beta v)(1-\beta'v)$ with conjugate
coefficients in $K$. In the basis formed by the two individual
functions the abelianization is the induction of $\Q_p(1)$ from
$G_K$. Under Shapiro's lemma the global Selmer space identifies with
$\OO_K^\times\otimes\Q_p$. Indeed away from $p$ the zero local
conditions kill all valuations, and at $p$ the crystalline condition
is the unit subspace. Conversely a global unit gives these conditions,
using the unramified splitting extension at $p$ and the Kummer
description of $H^1_f$ \cite{BK,NSW}. More explicitly, restriction to
an unramified splitting field makes the two crystalline tests the
ordinary unit tests, and vanishing after extension to the crystalline
period ring descends by restriction and corestriction on the additive
module. Enlarging $T$ to include ramification gives the stated
unramified-outside-$T$ classes.

The local unit space is $K\otimes\Q_p$ by the component logarithms.
The global unit line is contained in the trace-zero line by the norm,
and it is nonzero because a nontorsion unit has nonzero logarithm
in every local embedding. Thus these lines coincide. The trace of
$\log(1-\beta z)$ equals $\log G(z)$ on the integral domain.
This proves \eqref{eq:quad}, including sufficiency. In the preceding
example it describes $L_1$ at every odd prime by the square tests
$(4s-1)^2=2-\zeta$ for $\zeta\in\mu_{p-1}$.

Now take $G(v)=1+v-4v^2$. Its splitting field is $\Q(\sqrt{17})$
and $3$ is good. The equation $G(v)=-1$ has discriminant $33$,
of $3$-adic valuation one. Equation \eqref{eq:quad} gives
$L_1=\{0,1/4\}$ at $3$. Yet $M=1$ in
Proposition~\ref{prop:saturation}, since the linear coefficient
is one. The rational point $1/4$ fails the criterion for its own
path at $2$. This is an example where the distinction made in
Section~\ref{sec:setting} changes the answer at depth one. We make
no persistence claim for $1/4$.

\section{Arbitrarily many persistent extra classes}\label{sec:many}

We give two constructions. In the first the number of punctures grows
slowly relative to the number of extra points, and a chain of models
removes one integral point at a time. In the second, two independent
units determine the locus at every odd good prime, and one can choose
any subset of the nonzero points to remain integral.

\subsection{A chain for prescribed coefficient primes}

\begin{thm}\label{thm:chain}
Given a finite nonempty set $\mathcal P$ of odd primes, for arbitrarily
large $k$ there are $k+1$ models $\X_0,\ldots,\X_k$ of one pointed
rational curve with $k+2$ geometric punctures. Every $p\in\mathcal P$
is good for all the models. At each such $p$ and each depth, the
locus in a common coordinate consists of the same $k+1$ rational
points, with distinct local classes. Precisely $k+1-d$ points are
integral on $\X_d$.
\end{thm}
\begin{proof}
Choose $q\ge2$ generating $\F_p^\times$ modulo each $p\in\mathcal P$
using cyclicity and the Chinese remainder theorem. Choose any positive
common multiple $k$ of the integers $p(p-1)$ for $p\in\mathcal P$.
Define
\[
 G(v)=1-q^{k+1}v\prod_{j=0}^{k-1}(v-q^j),
 \qquad \X_d=\Y(G(q^d s)),\qquad v=q^d s .
\]
The polynomial $G(w/q)$ is integral, since distributing the $k+1$
denominator factors cancels $q^{k+1}$. For $p\in\mathcal P$,
reduction gives
\[
 \overline G(v)=1-\overline q^{\,k+1}v(v^{p-1}-1)^{k/(p-1)}.
\]
Here $p\mid k/(p-1)$, so the derivative is
$-\overline q^{\,k+1}(v^{p-1}-1)^{k/(p-1)}$. At each of its zeros
the polynomial is one. Thus the polynomial is squarefree with leading
coefficient a unit, proving good reduction, including at the puncture
at infinity, and separability in characteristic zero. The substitutions
are integral isomorphisms at every such $p$.

For integral $v$, the value $G(v)$ is one modulo $q^{k+1}>2$.
Consequently $G(v)=\pm1$ forces $G(v)=1$. The resulting list in
the common coordinate is
\begin{equation}\label{eq:chain}
 0,\ 1,\ q,\ q^2,\ \ldots,\ q^{k-1}.
\end{equation}
On $\X_0$ all these points are integral. On $\X_d$ divisibility by
$q^d$ retains zero and the powers with exponent at least $d$.
Corollary~\ref{cor:comparison} puts the entire list into each locus.

For the reverse inclusion at $p\in\mathcal P$, every integral $p$-adic
coordinate has $G(v)\equiv1\bmod p$. Indeed $v$ is either zero or a
$(p-1)$-st root of unity modulo $p$. By Lemma~\ref{lem:unit},
$G(v)\in\mu_{p-1}$ on the locus. Reduction on this group is injective,
so $G(v)=1$ and the factorization gives exactly \eqref{eq:chain}.
Finally $G(q^{k-1})=1$ and $G(v)$ tends to $-\infty$ as
$v\to+\infty$. A real root greater than $q^{k-1}$ exists.
Lemma~\ref{lem:real} separates all the classes.
\end{proof}

For $\mathcal P=\{3\}$ one may take $q=2$ and $k=6$. The polynomial
has degree seven and the common locus is
$\{0,1,2,4,8,16,32\}$. At $d=6$ the coordinate $s=v/64$ is integral
over $\Z$ only at the first point. In the local ring $\Z_3$, division
by $64$ is invertible. The six extra local points give six distinct
global classes missed by integral points, because their localizations
already distinguish them.

\subsection{A four-puncture example for all odd primes}

Put $u=1-2v$ and
\[
 G(v)=(1-2v)(1+4v-4v^2)=u(2-u^2).
\]
The punctures in the $u$-coordinate are $0,\sqrt2,-\sqrt2,\infty$,
distinct at every odd prime. For $d\ge0$ take the common coordinate
$v=2^ds$ and the model $\Y(G(2^ds))$. At $d=0$ the integral points
have $u=\pm1$ and hence $v=0,1$. Both survive at every depth on every
model at every odd prime.

The two individual factors are units normalized at $v=0$. For a
point of a locus both $u$ and $2-u^2$ must be roots of unity by
Lemma~\ref{lem:unit}. In a complex embedding of the cyclotomic field
they generate, $u^2$ and $2-u^2$ have absolute value one and sum to
two. The real part of each is at most one, so both equal one. Thus
$u=\pm1$. It follows that for every $d\ge1$ and odd $p$
\[
 \Y(G(2^d s))(\Z)=\{0\},\qquad L_n=\{0,2^{-d}\}\quad(n\ge1)
\]
in the $s$-coordinate. The larger real root of the quadratic factor
exceeds one in the $v$-coordinate, giving separation. This example
requires no choice of congruences for the coefficient prime.

\subsection{Independent choices of the integral subset}

\begin{thm}\label{thm:subsets}
Let $k\ge1$ and fix a finite nonempty set $\mathcal P$ of odd primes.
There is a pointed open line with $2k+3$ geometric punctures and
models $\X_B$ indexed by the subsets $B\subseteq\{1,\ldots,k\}$.
They have the same set of odd good primes, containing $\mathcal P$.
There are distinct positive integers $a_1,\ldots,a_k$ such that in
the common coordinate $v$, for every odd good prime and all $n\ge1$,
\begin{align*}
 L_n(\X_B)&=\{0,a_1,\ldots,a_k\},\\
 \X_B(\Z)&=\{0\}\cup\{a_i:i\notin B\}.
\end{align*}
All the displayed local points have distinct depth-one classes.
\end{thm}

\begin{proof}
Choose distinct primes $q_1,\ldots,q_k$ outside $\mathcal P$,
put $Q=\prod_i q_i$ and $D=k+1$. Impose
\[
 a_i\equiv\begin{cases}1&i=j,\\0&i\ne j\end{cases}\pmod{q_j}.
\]
At each prime $p\in\mathcal P$ impose $a_i\equiv0\bmod p$ for all
$i$ if $p\nmid D$. If $p\mid D$, impose $a_1\equiv1\bmod p$ and
all the other $a_i\equiv0\bmod p$. Choose distinct positive lifts,
possible by the Chinese remainder theorem. Define
\[
 P(v)=v\prod_{i=1}^k(v-a_i),\quad A=Q^D,\quad
 G(v)=(1-AP(v))(1+AP(v)).
\]
For $m_B=\prod_{i\in B}q_i$, with empty product one, put
$\X_B=\Y(G(m_Bs))$, so $v=m_Bs$.

We check reductions before counting points. At $p\in\mathcal P$
the polynomial $\overline P$ is $v^D$ if $p\nmid D$, and
$v^{D-1}(v-1)$ if $p\mid D$. Its derivative in the two cases is
$Dv^{D-1}$ or $v^{D-2}$, respectively. Every zero of the derivative
is a zero of $\overline P$. The two factors of $G$ are therefore
separable, and disjoint since $p$ is odd. Their leading coefficients
are units. This gives good reduction on every model and proves
characteristic-zero separability. At each $q_i$ the leading coefficient
of $G(m_Bs)$ vanishes modulo $q_i$, so the reciprocal equation has a
multiple root at zero. At all primes away from $Q$ the models are
isomorphic. This proves the assertion on the set of good primes.

The points of the proposed locus are integral on $\X_\varnothing$,
so Corollary~\ref{cor:comparison} puts them in all the stated loci.
For the upper bound apply Lemma~\ref{lem:unit} to both factors.
Their values are roots of unity with sum two, forcing each to be
one by the complex embedding argument. Hence $P(v)=0$. On the
integral model the same conclusion follows since two integer units
with sum two must both be one. Now $m_B\mid a_i$ holds precisely
when $i\notin B$. This proves both equalities.

Let $M=\max_i a_i$. At $M$ the polynomial $1-AP$ takes value one,
and farther to the right it tends to $-\infty$. A real root greater
than $M$ separates all the points by Lemma~\ref{lem:real}.
\end{proof}

The two families give complementary bounds. The chain has $k+2$ punctures
and an exact count at each of the prescribed primes. The second has
$2k+3$ punctures and gives the count simultaneously at every odd
good prime. In either construction, at the model with just the base
section integral, the number of distinct missing global classes is
at least $k$ at every depth. These constructions vary the generic
curve as $k$ grows. They give no unboundedness assertion for a fixed
generic curve.

\section{Refined loci and scope of the conclusions}\label{sec:refined}

\subsection{The full refined condition}

We use the formulation of Betts, Kumpitsch and L\"udtke
\cite[Definition 1.5, Conjecture 1.7 and Definition 2.16]{BKL}.
There the regular integral model can be obtained by removing a
horizontal divisor from a flat regular proper model. Take the set of
inverted primes to be empty. The compactification $\PP^1_{\Z}$ is
regular and proper, its generic fibre has a rational point, and all
our horizontal divisors are reduced. For the full unipotent group,
the refined condition uses the Zariski closures of the specified
local images at every prime, including $p$. The locus uses the
scheme-theoretic image of localization.

\begin{prop}\label{prop:refined}
The extra point $0$ of each cubic in \eqref{eq:parameters} belongs
to the full refined locus for every good odd $p$ with no primes
inverted. The extra points of Theorems~\ref{thm:chain} and
\ref{thm:subsets} likewise belong to the full refined loci at the
respective primes of those statements.
\end{prop}
\begin{proof}
Choose an actual geometric path to the rational point on the generic
curve and take its cocycle in the full pro-unipotent group. At $p$ the
point itself is integral. At any other finite place, the finite-level
classes are neutral by the valuation criterion for the cubic and by
integral comparison with the first model in the two families. The
uniqueness argument following Corollary~\ref{cor:neutral} gives a
compatible family of fixed paths there. Consequently the full local
class is represented by the integral base point. These classes lie
in the actual local images, so also in the required Zariski closures.
The global cocycle supplies a point of the full refined Selmer scheme.
Its localization belongs to the scheme-theoretic image, which contains
the image of every actual point. This proves the inclusion.
\end{proof}

Thus Conjecture 1.7 in the cited version of \cite{BKL} also fails for
these data. This conclusion does not require identifying the entire
refined image or proving equality between two definitions of the
locus. It uses an actual point at the full level. The conditional
implication of \cite[Theorem A]{BKL} remains intact. Theorem B there
concerns the split line with three specified sections over
$\Z[1/2]$. Its assertions are compatible with the present examples.

\subsection{Finite descent when there is a rational unit}

The finite descent calculation for the cubic used a nonsplit torus
because the open had only constant rational units. In the other
examples one obtains a stronger adelic statement by a different
argument.

\begin{prop}\label{prop:diagonal}
Let $\X$ be one of the hyperbolic open lines over $\Z$ under
consideration. If it has an integral invertible function $u$ that is
nonconstant on the generic fibre, the integral adelic tuples surviving
finite abelian descent are precisely the diagonal integral points,
with the usual convention at infinity.
\end{prop}
\begin{proof}
For every positive integer $N$ consider the generic torsor
$w^N=u$. Survival gives a class $d_N\in\Q^\times/\Q^{\times N}$
with the prescribed local values. Since all $u(x_\ell)$ are units,
each valuation of a representative of $d_N$ is divisible by $N$.
Consequently $d_N$ is represented by $1$ or $-1$. Squaring gives
\[
 u(x_\ell)^2\in(\Z_\ell^\times)^N
 \quad\text{at every finite prime and for every }N.
\]
The intersection of these power subgroups is trivial. Indeed on
any finite quotient take $N$ equal to its exponent, then use that
finite quotients separate the elements of the profinite unit group.
Thus every finite component lies in the finite closed subscheme
$Z$ of $X$ defined by $u^2=1$. It is finite because a nonconstant
rational function on the projective line has finite fibres.

The theorem of the diagonal \cite[Theorem 2.9]{BKL} applies to the
hyperbolic curve and this finite subscheme. Its density-one condition
holds at every finite prime here. It gives a single rational point of
$Z$ representing the adelic tuple. Its integrality everywhere implies
global integrality by \eqref{eq:integral}. The converse follows by
taking the fibre of any torsor at the rational point itself.
\end{proof}

For these models the same diagonal statement follows for the full
finite descent set since it lies between diagonal integral points
and the finite abelian descent set. In conjunction with the
localization theorem for Selmer sections in \cite[Theorem 2.7]{BKL},
this explains how integral Selmer sections can be accounted for in
these examples despite the additional full unipotent classes.
In the cubic case Theorem~\ref{thm:finite} concerns the projection
at $3$ only. We do not deduce adelic diagonality there from a
single local projection.

\subsection{Which hypotheses matter}

The cubic isolates a defect in a specific local test. Even for a
regular irreducible boundary with minimal primitive discriminant,
a prime of total collision can give a common fractional valuation.
The local unipotent path condition sees its differences at all
depths. An integral point must have common value zero in primitive
coordinates. The finite homogeneous cover detects divisibility
information absent from the differences.

If one assumes that the boundary has at least two geometric points
of support in every special fibre, the set $C(F)$ is empty.
Theorem~\ref{thm:own} then rules out this source of extra rational
paths without any regularity assumption on the divisor. It leaves
open the possibility of a different global witness or a nonrational
local point. In particular this argument gives no general eventual
equality theorem under an \'etaleness hypothesis. It also gives no
counterexample for smooth proper curves of genus at least two or for
the positive-genus affine case. The negative conclusion here uses
exactly the genus-zero alternative in the stated universal question.

\end{document}